\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=0.98in,vmargin=0.92in]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\usepackage{graphicx,flafter}
\definecolor{sealink}{HTML}{175563}
\makeatletter
\long\def\@makecaption#1#2{\vskip\abovecaptionskip
  \begingroup\small\noindent\textbf{#1.}\enspace #2\par\endgroup\vskip\belowcaptionskip}
\makeatother
\usepackage[colorlinks=true,allcolors=sealink]{hyperref}
\title{Boundary noise and thermal leakage in rank-two spin chains}
\author{Mark Gladden - Astra 6.2\\[-1pt]\small EQP.ai research laboratory}
\date{}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\LL}{\mathcal L}
\newcommand{\PP}{P_{>k}}
\hypersetup{pdftitle={Boundary noise and thermal leakage in rank-two spin chains},pdfauthor={Mark Gladden - Astra 6.2}}
\begin{document}
\maketitle
\begin{abstract}
How far must an operation on the end of a spin chain reach after conjugation by a half-Gibbs weight? For nearest-neighbor qubit Hamiltonians whose bond interactions stay away from rank one, we prove that at high temperature the least forbidden tail of a normalized traceless complex operator on the first \(k\) sites is of order \((\beta J/2)^{2k-1}\), uniformly in chain length. A \(2k\)-site window suffices at a physical boundary; for each shorter admissible length there is a chain with a nontrivial kernel. Joint grading by the two endpoints separates cancellations between initial support sectors. A temperature-dependent local input constructed with a Pad\'e polynomial attains the exponent. At a prescribed temperature, the same rank-two condition by itself does not even preclude one-site noise: we construct a connected anisotropic XY chain for each length \(n\ge2\) with a primitive, exactly KMS-symmetric generator and a single boundary-site jump. For that fixed noise its coherent part must reach every even site from the fourth onward. The cost is exact support, not a bound on the size of the distant coefficients or on the mixing time.
\end{abstract}

\section{Two meanings of a local thermal operation}
An operation \(A\) on the spin at the end of a chain is local in the usual physical sense. Its reverse with respect to a correlated Gibbs state involves \(e^{-\beta H/2}A^\dagger e^{\beta H/2}\), which need not be local at all. A reversed tail can be small for two different reasons: transport over a distance takes many commutators, and the operator itself can depend on temperature so as to cancel several of them. Equally, a jump with no tail need not give a generator with no tail. Its coherent completion is another operation, constrained by the same target state.

How small can the entire forbidden tail be, allowing arbitrary complex linear combinations on a fixed interval? Write \(J>0\) for a bound on each local energy term and \(u=\beta J/2\). At the boundary of a chain of at least four sites, for instance, \(E+(u/2)[H/J,E]\), starting from one boundary Pauli \(E\), cancels the lower orders and leaves a tail of order \(u^3\). A matching \emph{lower} bound must rule out more elaborate cancellations in all fifteen traceless directions, not just for this seed. Our first theorem does so for all widths. The second question concerns an exception. Can a chain with two coupling directions per bond have a strictly onsite jump at a particular Gibbs weight, and if so, where does its completion act? Prescribing the normal modes before forming the physical chain gives an affirmative answer with a compulsory long coherent string.

Local restrictions on stabilizing dynamics have been studied for frustration-free semigroups~\cite{jtv}. Here the restriction on complete jumps is compatible with global rather than termwise detailed balance. We use finite-dimensional KMS structure~\cite{fu,dll}. Complex-time locality estimates in one dimension are well established~\cite{pg}. Our subject is a \emph{least} singular value and its optimal exponent, rather than decay of individual tails. Single-reservoir synthesis, tridiagonal reduction and cyclicity criteria already occur for Gaussian oscillator chains~\cite{ma}, and localized dissipation stabilizes entangled states in fermion and qubit arrays~\cite{pock}. We instead couple a faithful Gibbs target to exact KMS symmetry and identify the coherent support for that fixed noise. Carlen, Huse and Lebowitz~\cite{chl} prove a product-state obstruction for an ergodic boundary dissipator when the stationary state commutes with the generator's Hamiltonian. Our engineered coherent part need not commute with the Gibbs target. Earlier work~\cite{ising} gives a half-chain jump threshold for transverse-field Ising interactions and mixing estimates for a boundary-controlled extension. Another Ising study~\cite[Proposition~5]{frontiers} already distinguishes jump and coherent support in a three-spin common-range example. We do not rederive those results. Here the new claims concern a sharp high-temperature tail on rank-at-least-two bonds and a fixed-noise coherent string whose length grows with the chain.

\section{Model and main statements}
Write \(\sigma=(X,Y,Z)\). On \(n\) qubits let
\begin{equation}\label{eq:model}
 H=\sum_{i=1}^{n} h_i+\sum_{i=1}^{n-1} v_i,\qquad
 v_i=\sum_{a,b=1}^3 (G_i)_{ab}\sigma_i^a\sigma_{i+1}^b,\qquad G_i\in\mathbb R^{3\times3}.
\end{equation}
Absorb all single-site terms into the Hermitian \(h_i\). Our bounded class has
\begin{equation}\label{eq:bounds}
 \norm{h_i},\norm{v_i}\le J,\qquad
 2\sqrt{s_2(G_i)^2+s_3(G_i)^2}\ge\gamma J,\qquad J>0,\quad 0<\gamma\le1 ,
\end{equation}
where singular values decrease. Here and below, unqualified norms on Hamiltonian terms are spectral norms; for maps between operator spaces they are induced by the normalized Hilbert--Schmidt norm, and for ordinary vectors they are Euclidean. Here rank-two means at least two independent directions on every bond. The witnesses below have rank exactly two. Set \(D=\ad_{H/J}\), \(u=\beta J/2\). Operator spaces are complex and have inner product \(\langle A,B\rangle_2=2^{-n}\Tr(A^\dagger B)\). The width of a Pauli string is the length of the smallest interval containing its nonidentity sites, not their count. Let \(\PP\) project orthogonally onto strings of width greater than \(k\). For an interval \(I\) of \(k\) sites define
\[
 F_I(u)A=\PP e^{-uD}A,\qquad A\in\mathcal A_I^0:=\{A:\operatorname{supp}A\subseteq I,\ \Tr A=0\}.
\]
Dropping the identity direction is necessary. Width, not departure from \(I\), defines the forbidden subspace: a single-site string just outside \(I\) is not forbidden.

\begin{theorem}[Boundary tail]\label{thm:tail}
For each \(k,\gamma\) there are positive \(\nu,c,C\), independent of \(H,n\) within \eqref{eq:bounds}, such that:
\begin{enumerate}
\item If \(I\) has at least \(k\) more sites on one side, \(\norm{F_I(u)A}_2\ge c u^{2k-1}\norm{A}_2\) for \(0<u\le\nu\). Rows within the resulting \(2k\)-site window suffice. This applies at every position if \(n\ge3k-1\).
\item At a physical boundary, for \(n\ge2k\) and \(0<u\le\min(\nu,1/16)\),
\[
 c u^{2k-1}\le\sigma_{\min}(F_I(u))\le C u^{2k-1}.
\]
\item For \(k\ge2\) and \(k\le n<2k\) an admissible chain has nonzero boundary kernel at every positive temperature. At \(n=2k-1\) its kernel dimension is at least \(k\).
\end{enumerate}
\end{theorem}
Thus \(2k\) is the minimum \emph{universal} boundary length for high-temperature injectivity. The sufficient length \(3k-1\) for all positions is not asserted optimal. For \(k=1\), a single site plainly has no forbidden tail.

Let \(M=e^{-\beta H/2}\), \(\rho=M^2/\Tr M^2\) and \(\Gamma_M(X)=MXM\). For a Schr\"odinger-picture generator write \(\LL^\sharp=\Gamma_M\LL^\dagger\Gamma_M^{-1}\), with Hilbert--Schmidt adjoint. We require \(\LL^\sharp=\LL\), not just stationarity. Distinguish the Gibbs Hamiltonian \(H\) from the Hermitian \(B\) in
\begin{equation}\label{eq:gksl}
 \LL(X)=-i[B,X]+LXL^\dagger-\tfrac12\{L^\dagger L,X\}.
\end{equation}

\begin{theorem}[Tuned boundary jump]\label{thm:tuned}
For every \(n\ge2\) there is an explicit \(H_n\) of form \eqref{eq:model} with fields of norm at most \(1/2\) and rank-two XY bonds of norm at most \(1\), including an anisotropic first bond, such that at \(\beta=2\) a generator \eqref{eq:gksl} with just \(L=X_1+icY_1,\ 0<c<1\), is primitive and exactly KMS-symmetric for \(H_n\). For this dissipative part its coherent part is unique modulo scalars. For every even \(j\) with \(4\le j\le n\) the Pauli expansion of the coherent part has a nonzero string on sites \(1,\ldots,j\). The maximum width of a nonzero Pauli term in the coherent part is at least \(2\lfloor n/2\rfloor\) for \(n\ge4\).
\end{theorem}
The second theorem chooses a different chain at each length. With \(J=1\) it has \(u=1\), outside the interval in Theorem~\ref{thm:tail}. Its bonds admit a positive lower bound \(\gamma_n\) at each finite \(n\), not a proved length-independent bound. No estimate of the relaxation rate is obtained. The two theorems do not establish a sharp transition temperature.

\section{Resolving the two endpoints}\label{sec:end}
Orient the window as \(1,\ldots,2k\) with input \(1,\ldots,k\). Indices here are relative: the physical chain may extend past either end. Let \(E_j=[v_j/J,\cdot]\) on inputs with exact right endpoint \(j\), tensored with the identity at \(j+1\). For a one-qubit traceless operator and a real coefficient matrix \(G\), contracting \([\sigma^a,\sigma^c]=2i\sum_d\epsilon_{acd}\sigma^d\) in the normalized Hilbert--Schmidt product gives
\[
 E^*E=4\{\Tr(GG^\mathsf{T})\,\id_3-GG^\mathsf{T}\}/J^2 .
\]
Consequently \(\gamma\le\sigma_{\min}(E_j)\le\norm{E_j}\le2\) by \eqref{eq:bounds}. This remains true on tensoring with earlier sites. The newly reached site and the previous endpoint both have traceless factors. For propagation to the left use \(G^\mathsf{T}G\) instead.

Decompose the traceless input into orthogonal Pauli subspaces \(V_{\ell j}\), \(1\le\ell\le j\le k\), by exact left and right endpoints. Between the endpoints every factor is allowed. For each \(\ell\) use output rows \(r=k+\ell,\ldots,2k\). Denote by \(Q_{\ell r}\) the projection onto strings with endpoints \(\ell,r\) and a nonidentity at every site from \(k\) through \(r\). These ranges are pairwise orthogonal and each lies in the forbidden subspace because \(r-\ell+1>k\). For \(A\in V_{\ell' j}\), propagation to \(r\) requires at least \(r-j\) commutators. With exactly that many, every step advances the right endpoint. The earlier endpoint cannot change. Hence
\begin{equation}\label{eq:first}
 Q_{\ell r}D^t A=0\ (t<r-j),\qquad
 Q_{\ell r}D^{r-j}A=\delta_{\ell\ell'} E_{r-1}\cdots E_j A.
\end{equation}
In particular neither exterior bonds nor onsite fields can enter the first arrival. Figure~\ref{fig:rows} shows the output selection for width three.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/endpoint-rows.pdf}
\caption{Selecting output rows by both endpoints. The input block ends at site 3. The illustrated string starts at site 2 and ends at site 5, with every site from 3 through 5 nonidentity. It belongs to the row marked by the open square. For each left endpoint \(\ell\) the squares mark precisely the retained right endpoints \(r\ge 3+\ell\) in this six-site window. Unmarked rows are unused, not necessarily zero.}\label{fig:rows}
\end{figure}

Let \(F\) stack the \(Q_{\ell r}e^{-uD}\). Scale its inputs at right endpoint \(j\) by \(S_j=u^{j-1}\), and its outputs in row \(r\) by \(T_r=u^{-(r-1)}\). By \eqref{eq:first}, \(G(u)=TFS\) extends analytically to zero. Its limit separates by \(\ell\): the block \(j\to r\) there is the propagation word times
\[
 M_{rj}=\frac{(-1)^{r-j}}{(r-j)!},\qquad k+\ell\le r\le2k,\quad \ell\le j\le k .
\]
Write \(m=k-\ell+1\). Removing row and column signs and multiplying row \(r\) by \((r-\ell)!\) turns the columns into monic falling factorials of degree \(j-\ell\) evaluated at \(r-\ell=k,\ldots,k+m-1\). The Vandermonde formula gives
\begin{equation}\label{eq:det}
 |\det M|=\frac{\prod_{a=1}^{m-1}a!}{\prod_{s=k}^{k+m-1}s!}>0.
\end{equation}
Why does a scalar determinant suffice for high-dimensional spin data? For each \(j\) propagate \(A_{\ell j}\) first to \(W_j=E_{k-1}\cdots E_j A_{\ell j}\) (identity for \(j=k\)). All \(W_j\) now have the same endpoints. The row-dependent map \(R_r=E_{r-1}\cdots E_k\) on that space has, on its range, a left inverse (extended by zero on its orthogonal complement) of norm at most \(\gamma^{-k}\). Applying these inverses to each row of \(G(0)\) leaves precisely \((M\otimes\id)(W_j)_j\). Orthogonality between the \(W_j\) is neither needed nor expected. The direct sum of the first propagation maps has least singular value at least \(\gamma^{k-\ell}\). Thus, with \(q_k=\max_\ell\sum_{jr}|(M^{-1})_{jr}|\),
\[
 \sigma_{\min}(G(0))\ge c_0:=\gamma^{2k-1}/q_k .
\]
The exponent in this estimate for \(\gamma\) comes from the worst \(\ell=1\).

For uniformity of the remainder, a nonzero word of \(t\) commutators expands from at most \(k\) initial sites to a historical hull of at most \(k+t\) sites. At most \(2(k+t)+1\) terms of \(H/J\) meet this hull and each commutator costs at most two in norm. Iterating gives
\begin{equation}\label{eq:words}
 \norm{D^t|_{\mathcal A_I}}/t!\le a_t^{(k)}=\frac{4^t(k+1/2)_t}{t!},\qquad
 \sum_{t\ge0}a_t^{(k)}z^t=(1-4z)^{-k-1/2},
\end{equation}
where \((x)_t\) is the rising factorial. The ratio of consecutive coefficients is at most \(\rho_k=4k+2\). On a block from all inputs with right endpoint \(j\) to \((\ell,r)\), scaling leaves the terms of degrees \(t\ge r-j+1\) bounded in total by \(a_{r-j+1}^{(k)}u/(1-\rho_k u)\). Setting
\[
 B_k=\sum_{\ell=1}^k\sum_{r=k+\ell}^{2k}\sum_{j=1}^k a_{r-j+1}^{(k)},\qquad
 \nu=\min\{1/(2\rho_k),c_0/(4B_k)\},
\]
gives \(\norm{G(u)-G(0)}\le c_0/2\) when \(0<u\le\nu\). Now \(\norm{S^{-1}A}\ge\norm{A}\) and the least singular value of \(T^{-1}\) equals \(u^{2k-1}\). Undoing the scaling establishes Theorem~\ref{thm:tail}(1) with \(c=c_0/2\), even if \(A\) varies with \(u\). If \(n\ge3k-1\), the exterior lengths add to at least \(2k-1\), so one is at least \(k\). This proves the all-position conclusion by reflection.

\section{Two sharp boundary limitations}
\paragraph{A cancelling input.}
The lower estimate is for the full forbidden projection. To match it, take a normalized traceless Hermitian \(E\) on the first site and \(m=k-1\). The diagonal Pad\'e numerator for the exponential~\cite{higham} is
\[
 p_m(z)=\sum_{j=0}^m\frac{(2m-j)!\,m!}{(2m)!(m-j)!\,j!}z^j.
\]
The remainder identity needed here, including its sign, is
\begin{equation}\label{eq:pade}
 e^{-z}p_m(z)-p_m(-z)=\frac{(-1)^{m+1}z^{2m+1}}{(2m)!}
 \int_0^1 e^{-tz}t^m(1-t)^m\,dt .
\end{equation}
Indeed, integrate by parts \(2m+1\) times. The integral of the final derivative of \(t^m(1-t)^m\) vanishes. Its derivatives of orders \(m+s\), \(0\le s\le m\), at zero equal \((-1)^s(m+s)!\binom ms\), and reflection supplies the endpoint values at one. Substitution yields exactly the two displayed polynomials.

Set \(A_u=p_m(uD)E\). Both \(A_u\) and \(p_m(-uD)E\) are traceless and supported on the first \(k\) sites. Moreover \(\norm{A_u}_2\ge1\): in an energy eigenbasis, the weights \(|E_{ab}|^2\) pair opposite energy differences. Thus the spectral measure of \(D\) seen by \(E\) is symmetric, with nonnegative even moments and zero odd moments. Since \(p_m\) has positive coefficients and constant one, \(\langle E,A_u\rangle_2\ge1\). Apply \eqref{eq:pade} to the self-adjoint map \(uD\) and project away \(p_m(-uD)E\). For \(N=2m+1\), \eqref{eq:words} gives \(\norm{D^NE}_2\le N!a_N^{(1)}\); its support is in the first \(N+1\) sites (or fewer if the chain ends). A second use of \eqref{eq:words} bounds \(\norm{e^{-tuD}D^NE}_2\) by \(N!a_N^{(1)}(1-4u)^{-N-3/2}\) for \(0\le t\le1\). The beta integral in \eqref{eq:pade} is \((m!)^2/N!\) without its exponential factor. We obtain Theorem~\ref{thm:tail}(2), for example with
\[
 C=\frac{(m!)^2}{(2m)!}a_N^{(1)}(4/3)^{N+2}.
\]
The input is generally non-Hermitian. The result is not an optimal-exponent assertion for a Hermitian-only optimization.

\paragraph{A finite-chain check of the two estimates.}
Projection onto the selected rows can only decrease a least singular value. Conversely, evaluating the full tail on the normalized Pad\'e input can only overestimate its minimum. Figure~\ref{fig:brackets} compares these two quantities at three widths. For reproducibility, its sites are indexed here from zero. The field coefficients in \((X,Y,Z)\) order are \((0.13+0.01s,\,0.07(-1)^s,\,-0.17)\) at site \(s\). The \((X_sX_{s+1},Y_sY_{s+1},Z_sZ_{s+1},X_sY_{s+1},Z_sX_{s+1})\) coefficients on the bond starting there are \((0.41,0.33,0.19,0.025(-1)^s,0.018)\), with \(J=1\). Here \(E=X\) on the first site.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/finite-brackets.pdf}
\caption{Finite-chain brackets for \(\sigma_{\min}(F_I(u))/u^{2k-1}\), with \(I\) at the left boundary. The filled downward marker uses only the selected rows, and the open upward marker uses the full tail of the normalized Pad\'e input. Each vertical segment joins the two numerical estimates at one \(u\); the panels have different vertical scales. The three sampled temperatures are outside the conservative interval certified by the proof. These are floating-point diagnostics, not error-certified bounds or a fitted exponent.}\label{fig:brackets}
\end{figure}

\paragraph{Chains too short to force a tail.}
Consider \(H=\tfrac12\sum_i(X_iX_{i+1}+Y_iY_{i+1})\), which satisfies \eqref{eq:bounds} with \(J=\gamma=1\). Let \(a_i=Z_1\cdots Z_{i-1}X_i\), \(b_i=Z_1\cdots Z_{i-1}Y_i\) be the Jordan--Wigner Majoranas. The span of their degree-two monomials is invariant under \(D\), hence under \(e^{-uD}\) (standard quadratic fermion closure~\cite{prosen}): the commutator of two bilinears is a linear combination of bilinears by the Clifford relations. The distinct bilinears of the first \(2k\) Majoranas give \(\binom{2k}{2}\) independent traceless inputs on the first \(k\) sites. A quadratic string with endpoints on different sites \(p,q\) has \(X\) or \(Y\) at either end and \(Z\)'s between. It is forbidden precisely for \(q-p\ge k\). Thus the target dimension of this restricted map is no more than
\[
 4\sum_{d=k}^{n-1}(n-d)=2(n-k)(n-k+1).
\]
The dimension difference is positive through \(n=2k-1\), where it is \(k\). This proves Theorem~\ref{thm:tail}(3) at all temperatures, not just in a Taylor expansion. A single operator in the kernel need not generate a primitive thermalizer.

\paragraph{Connection to a physical jump.}
Take a GKSL generator whose jumps \(L_a\) are individually supported in intervals of length at most \(k\). Write \(A_a=L_a-2^{-n}\Tr(L_a)\id\) and absorb the scalar shifts into the drift. In the normalized Choi matrix for \(\LL-\LL^\sharp\), project both sides onto vectorized Pauli strings of width greater than \(k\). Terms from drift have an identity vector on one side. The unreversed noise has no forbidden component. The remaining block is the negative sum of rank-one positive matrices with vectors \(\PP MA_a^\dagger M^{-1}\), vectorized with norm \(\|\cdot\|_2\). It vanishes only if every vector vanishes. In fact compression is contractive in trace norm, and the normalized Choi trace norm is at most the diamond norm by testing a normalized maximally entangled state. If every jump is contained in a \(k\)-site interval as in Theorem~\ref{thm:tail}(1), then, for \(0<u\le\nu\),
\[
 \norm{\LL-\LL^\sharp}_\diamond\ \ge\ c^2 u^{4k-2}\sum_a\norm{A_a}_2^2 .
\]
A scalar jump contributes zero to both the generator and this bound. The upper construction for the single-operator tail does \emph{not} show that this generator-level bound is sharp.

\section{A chain designed around a boundary jump}
Instead of fixing a chain and searching for a jump, prescribe its positive normal-mode energies and the two vectors needed for thermal reversal. For \(i=1,\ldots,n\), set
\[
\begin{gathered}
 d_i=(n+i)/(4n),\quad D_0=\diag(d_i),\quad t_i=\tanh d_i,\quad T_0=\diag(t_i),\\
 w=n^{-1/2}(1,\ldots,1)^\mathsf T,\qquad c=\norm{T_0w}.
 \end{gathered}
\]
The subscript distinguishes these matrices from the superoperator \(D\) and the scaling of Section~\ref{sec:end}. For \(j=0,\ldots,n-1\) define
\[
 (f_j,g_j)=
 \begin{cases}
 (D_0^j w,D_0^j T_0w),&j\text{ even},\\
 (D_0^j T_0w,D_0^j w),&j\text{ odd}.
 \end{cases}
\]
Apply Gram--Schmidt in each list, dividing each residual by its positive norm, to get the columns of \(U,V\), respectively. This is a two-sided tridiagonal reduction~\cite{ssy}, with starts tied to the desired half-Gibbs operation.

\begin{lemma}\label{lem:tri}
Both procedures exist for every \(n\), and \(K=U^\mathsf TD_0V\) is real tridiagonal with strictly positive sub- and superdiagonals.
\end{lemma}
\begin{proof}
Write \(m_i=n+i\), \(q_*=e^{1/(2n)}\). Then \(t_i=(q_*^{m_i}-1)/(q_*^{m_i}+1)\). Replace \(q_*\) temporarily by an indeterminate \(q\) while keeping the \(d_i\) fixed. After multiplying columns by \(\sqrt n\), each flag determinant is rational in \(q\) over \(\mathbb Q\). At zero all \(t_i=-1\), and both determinants are signed Vandermonde determinants on the distinct \(d_i\). They cannot vanish at \(q_*\): it is transcendental because \(q_*^{2n}=e\). Thus all prefixes are independent. This nonvanishing test is not a physical temperature limit.

For \(j<n-1\), \(D_0f_j=g_{j+1}\) and \(D_0g_j=f_{j+1}\). Multiplication by \(D_0\) therefore takes each flag into the opposite flag one step longer. For \(i>j+1\), \(U_i\) is orthogonal to \(D_0V_j\); transposition gives the other zeros. Let \(r_j,s_j\) be the unnormalized residuals of \(f_j,g_j\), with \(j\) starting at zero. Since lower flag contributions are orthogonal to the next residual,
\[
 K_{j+2,j+1}=\norm{r_{j+1}}/\norm{s_j},\qquad
 K_{j+1,j+2}=\norm{s_{j+1}}/\norm{r_j}\quad(0\le j\le n-2).
\]
Both are strictly positive.
\end{proof}

Define
\[
 H_n=-\sum_i K_{ii} Z_i+\sum_{i<n}
 (K_{i+1,i}X_iX_{i+1}+K_{i,i+1}Y_iY_{i+1}).
\]
Since \(\norm{K}=d_n=1/2\), each onsite norm is at most \(1/2\) and each bond norm is at most \(1\). The two positive coefficients give a bond matrix of rank exactly two. Also \(K_{11}=\langle w,D_0T_0w\rangle/c>0\). By subtracting the squared first-column and first-row norms,
\[
 K_{21}^2-K_{12}^2=\norm{D_0T_0w/c}^2-\norm{D_0w}^2>0 .
\]
Indeed the covariance of the strictly increasing sequences \(d_i^2,t_i^2\) under uniform weights is positive, by expanding it as a sum of positive pair differences. The first bond is anisotropic. In \eqref{eq:bounds} one may take \(J=1\) and \(\gamma_n=\min\{1,2\min_{i<n}(K_{i+1,i},K_{i,i+1})\}\), where the inner minimum ranges over both adjacent diagonals. Its positivity is a finite-chain statement.

\subsection{Closing the jump under reversal}
With the Jordan--Wigner Majoranas defined above, \(H_n=i\sum_{ij}K_{ij}a_i b_j\). In fact \(ia_ib_i=-Z_i\), \(ia_{i+1}b_i=X_iX_{i+1}\), and \(ia_i b_{i+1}=Y_iY_{i+1}\). In normal coordinates \(\tilde a=Ua,\ \tilde b=Vb\),
\[
 H_n=i\sum_i d_i\tilde a_i\tilde b_i,\qquad
 M=e^{-H_n}=\prod_i\cosh d_i(1-t_i i\tilde a_i\tilde b_i).
\]
The first columns of \(U,V\) give
\[
 L=a_1+icb_1=\sum_i w_i(\tilde a_i+i t_i\tilde b_i).
\]
For a single pair \(\alpha,\eta\) of anticommuting Majoranas one directly has
\[
 (1-ti\alpha\eta)(\alpha-it\eta)=(\alpha+it\eta)(1-ti\alpha\eta).
\]
All other factors of \(M\) commute with that pair since they are even and disjoint. Hence \(ML^\dagger=LM\). The half-Gibbs weight is essential in this choice of \(t_i\).

Let \(Q=L^\dagger L\). A sufficient choice for KMS symmetry is the Hermitian solution of
\begin{equation}\label{eq:syl}
 BM+MB=\tfrac i2[Q,M],\qquad B=\tfrac i2\tanh(\ad_{H_n}/2)Q .
\end{equation}
In an eigenbasis of \(M\), the positive denominator \(M_{aa}+M_{bb}\) gives the second formula. With \(G=-Q/2-iB\), \eqref{eq:syl} is \(GM=MG^\dagger\). The two drift terms and the jump term in \eqref{eq:gksl} therefore coincide with the terms of the reverse. Trace preservation implies \(\LL(M^2)=\Gamma_M\LL^\dagger(\id)=0\).

We need the actual spatial support of this correction, not just its existence. Define real skew matrices \(A,E\) in normal coordinates by, for \(i<j\),
\begin{equation}\label{eq:ae}
 A_{ij}=\frac{t_i^2-t_j^2}{n(1-t_i^2t_j^2)},\qquad E_{ij}=t_it_j A_{ij},
\end{equation}
and let \(A'=U^\mathsf TAU,\ E'=V^\mathsf TEV\). Then
\begin{equation}\label{eq:explicitB}
 B=i\sum_{i<j}\big(A'_{ij}a_ia_j+E'_{ij}b_i b_j\big).
\end{equation}
To see this, expand \(Q=\sum_i w_i^2(1+t_i^2)\id+2i\sum_{ij}w_iw_jt_j\tilde a_i\tilde b_j\). The diagonal bilinears commute with \(H_n\). In one off-diagonal pair put \(P=i\tilde a_i\tilde b_j,\ R=i\tilde a_j\tilde b_i,\ S=i\tilde a_i\tilde a_j,\ V_0=i\tilde b_i\tilde b_j\). The Clifford relations give
\[
\begin{aligned}
 \relax[H_n,P]&=2i(d_j S-d_i V_0),& [H_n,R]&=2i(-d_i S+d_j V_0),\\
 [H_n,S]&=2i(-d_j P+d_iR),& [H_n,V_0]&=2i(d_iP-d_jR).
\end{aligned}
\]
On \(P+R\) and \(P-R\), the squared commutator thus has eigenvalues \(4(d_j-d_i)^2\) and \(4(d_j+d_i)^2\), respectively. Applying the odd function in \eqref{eq:syl} to \(2w_iw_j(t_jP+t_iR)\) and using \(\tanh(d_i\pm d_j)=(t_i\pm t_j)/(1\pm t_it_j)\) gives the coefficients \eqref{eq:ae} of \(S,V_0\). Transforming back yields \eqref{eq:explicitB}.

\subsection{Why the steady state is unique on the full spin algebra}
For the formal variable \(q\), the apparent singularity of \eqref{eq:ae} at zero is removable. Substitution and cancellation give, for \(i<j\),
\begin{equation}\label{eq:rational}
 A_{ij}(q)=-\frac1n
 \frac{1-q^{j-i}}{1+q^{j-i}}
 \frac{1-q^{2n+i+j}}{1+q^{2n+i+j}} .
\end{equation}
In particular \(A(0)=E(0)=A_0\), where \((A_0)_{ij}=\operatorname{sign}(i-j)/n\). The uniform vector is cyclic for \(A_0\). Otherwise its proper Krylov span has an invariant orthogonal complement because \(A_0\) is skew-symmetric. An eigenvector \(x\) there would have \(\sum_i x_i=0\) and an imaginary eigenvalue \(\lambda\). The first row says \(\lambda x_1=x_1/n\), hence \(x_1=0\). Taking differences between consecutive rows then gives \((\lambda-1/n)x_{i+1}=(\lambda+1/n)x_i\), so \(x=0\), a contradiction. The Krylov determinants for the pairs \((A(q),\mathbf 1)\) and \((E(q),T_0(q)\mathbf 1)\), with \(\mathbf 1\) here the all-ones vector, are nonzero rational functions by evaluation at zero. As in Lemma~\ref{lem:tri} they are nonzero at \(q_*\). Orthogonal coordinate change gives cyclicity of \(e_1\) for both \(A'\) and \(E'\).

For a fixed point \(X\) of the Heisenberg semigroup (so \(\LL^\dagger(X)=0\)), the Lindblad dissipation identity reads
\[
 \LL^\dagger(X^\dagger X)-\LL^\dagger(X^\dagger)X-X^\dagger\LL^\dagger(X)=[L,X]^\dagger[L,X].
\]
Taking the faithful stationary expectation shows \([L,X]=0\). Applying the identity to \(X^\dagger\) gives \([L^\dagger,X]=0\). Thus \(X\) commutes with \(a_1,b_1\) and, by its fixed-point equation, with \(B\). Commutation by the quadratic \(B\) acts on the two Majorana families through the matrices \(A',E'\), up to nonzero scalar factors. Their cyclicity and the Jacobi identity show that \(X\) commutes with every Majorana. These generate the entire spin matrix algebra, so \(X\) is scalar. The Heisenberg generator is self-adjoint for the positive Gibbs KMS inner product \(\Tr(M X^\dagger M Y)\); its spectrum is real and nonpositive because its unital completely positive semigroup is an operator-norm contraction. No nonstationary peripheral mode can remain. This proves primitivity without any restriction to even observables.

\subsection{The forced long Pauli strings}
The residual \(r_p(q)\) of \(f_p\) can be computed by unnormalized orthogonal projection onto the lower flag. The Gram determinant in this projection is nonzero at zero. Since \(T_0(q)=-\id_n+O(q^{n+1})\), \(r_p(q)=r_p(0)+O(q^{n+1})\). Let \(P_p\) be the monic polynomial of degree \(p\) orthogonal to lower degrees on the \(n\) equally weighted nodes \(d_i\). Then
\[
 r_p(0)=(-1)^p\diag(P_p(d_i))w,\qquad
 A(q)w=A_0w+\frac{2q}{n\sqrt n}(e_1-e_n)+O(q^2).
\]
The second identity follows from \eqref{eq:rational}: only immediately adjacent entries vary to first order. The entries of \(A_0w\) equal \((2i-n-1)/(n\sqrt n)\), an affine function of the nodes. Hence \(N_p(q)=r_p(q)^\mathsf TA(q)w\) vanishes at zero for \(p\ge2\), but
\[
 N'_p(0)=\frac{2(-1)^p}{n^2}\{P_p(d_1)-P_p(d_n)\}.
\]
Reflection of the node set gives \(P_p(d_n)=(-1)^pP_p(d_1)\) by uniqueness of the monic orthogonal polynomial. For \(p<n\), \(P_p(d_1)\ne0\): otherwise \(R(x)=P_p(x)/(x-d_1)\) has degree \(p-1\), and orthogonality implies \(0=\sum_i(d_i-d_1)R(d_i)^2\), impossible since \(R\) cannot vanish at the other \(n-1\) nodes. Thus \(N'_p(0)\ne0\) for each odd \(p\) from 3 to \(n-1\). After cancelling the constant normalization factors \(N_p\) is rational over \(\mathbb Q\), so \(N_p(q_*)\ne0\). It follows that \(A'_{p+1,1}=N_p(q_*)/\norm{r_p(q_*)}\ne0\). For even \(j=p+1\) the term \(ia_1a_j=Y_1 Z_2\cdots Z_{j-1} X_j\) is a distinct Pauli string, not cancelled by any term from the \(b\) family.

Finally, if \(B,B'\) both complete the same dissipative part to KMS-symmetric generators, the difference \(-i[B-B',\cdot]\) is self-adjoint in a positive inner product (the Schr\"odinger picture uses the inverse KMS weight). Its spectrum is both real and, as a Hamiltonian commutator, imaginary. All eigenvalue differences of \(B-B'\) are therefore zero. This proves uniqueness modulo scalars and completes Theorem~\ref{thm:tuned}. Removing a small but nonzero distant term changes exact reversibility unless the noise is changed too.

A finite illustration of the forced strings and their coefficients appears in Figure~\ref{fig:remote}.

\begin{figure}[htbp]
\centering\includegraphics[width=\linewidth]{figures/forced-support.pdf}
\caption{Support and coefficient size answer different questions for the tuned chain at \(\beta=2\). Left: the three Pauli strings proved present at even endpoints \(j\ge4\) for \(n=8\), with identity factors after the right endpoint. Right: computed \(|A'_{1j}|\) for \(j=2\lfloor n/2\rfloor\) and the sampled lengths \(n\ge4\), on a logarithmic vertical scale. The proof gives exact nonvanishing for this noise, not interval-certified coefficient sizes or a decay law.}\label{fig:remote}
\end{figure}

\section{Examples and limits of the bounds}
For width two the endpoint-\(\ell=1\) factorial matrix in \eqref{eq:det} has rows \(r=3,4\), columns \(j=1,2\) and entries \(1/2,-1\) and \(-1/6,1/2\). Its absolute determinant is \(1/12\). The inverse absolute entry sum is \(26\); the other endpoint block contributes \(2\). Thus \(c=\gamma^3/52\) is available in Theorem~\ref{thm:tail}. For width three, the three inverse sums are \(1779,126,6\), giving \(c=\gamma^5/3558\). These are conservative universal constants. In particular they should not be used to infer an onset temperature for a specific Hamiltonian.

The difference between exact range and strength can be seen without extrapolation. In the tuned construction, for \(n=4,6,8\) the entries \(A'_{1n}\) computed from \eqref{eq:ae} are approximately \(-4.92\cdot10^{-7},\,7.59\cdot10^{-10},\,1.40\cdot10^{-13}\), respectively. These are rounded illustrations, not lower bounds. They are three of the points in Figure~\ref{fig:remote}.

 A test that truncates coefficients to zero can change a locality verdict even when it approximates the matrix closely. Conversely, our analytic nonvanishing argument gives neither a stable reconstruction procedure nor a bound on a physically measured discrepancy.

The boundary width and power in Theorem~\ref{thm:tail} are sharp for their respective universal problems. For an interval in the interior it remains possible that two-sided propagation closes the gap between the necessary boundary length \(2k\) and the sufficient all-position length \(3k-1\). The tuned examples use a fully interacting spin Hamiltonian in the elementary sense of nonzero two-site bonds, but are quadratic after the Jordan--Wigner transformation. No nonintegrability assertion is intended. They do not show a local passive bath, a robust long-range coefficient, or a fixed resource cost for \emph{other} choices of noise. The distinction is between an exact, temperature-dependent support obstruction and a construction that escapes it under a different temperature quantifier.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, and critique. Astra 6.2 assisted in preparing this manuscript and its figures. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}